\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\mean}[1]{\langle #1\rangle}

\title[Magnetic heating with unique particle paths]{Magnetic heating at vanishing resistance\\ in flows with unique particle paths}
\author{Chris Ozols}
\date{December 31, 2026}
\subjclass[2020]{76W05 (primary), 35Q31, 76B03 (secondary)}
\keywords{induction equation, resistive heating, anomalous dissipation, Euler equations}

\begin{document}

\begin{abstract}
A weak magnetic field $B$ is carried by an incompressible fluid in a periodic box of side $2\pi$ and does not act back on the flow. We ask whether it can keep producing heat as the electrical resistance $\eta$ tends to zero, although its energy stays bounded and every fluid particle has exactly one path. For a passive scalar such as a dye this is impossible if the velocity is continuous and has unique particle paths both forward and backward in time. This follows from a theorem of Drivas and Eyink. For the magnetic field we give an example with unique paths on the time interval $[0,1]$. The energy is half the spatial mean of $|B|^2$, and for $\eta>0$ the heat is $\eta$ times the time integral of the spatial mean of $|\operatorname{curl}B|^2$. The example is an explicit shear flow that solves the Euler equations with a force. Velocity and force are smooth before time one and continuous up to time one, when the velocity loses its smoothness, and at time one every particle is back at its starting point. For the uniform initial field $(1,0,0)$ the energy is at most $5/2$ for every $\eta\ge0$, and the heat tends to $1/84$ as $\eta\to0$ through all positive values. The heat is supplied by the work of the flow on the field. The case of an unforced flow that is smooth until its first singular time remains open. Theorem~1 has been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

The motion of a conducting fluid stretches and folds a magnetic field, and electrical resistance turns the resulting currents into heat. We consider a field that is too weak to act on the flow (the kinematic case). Then the velocity $u$ is given, with $\dv u=0$, and the field $B$ solves the induction equation
\begin{equation}\label{eq:ind}
\partial_tB=\curl(u\times B)+\eta\Delta B,\qquad \dv B=0,\qquad B(0)=B_0 .
\end{equation}
Here $\eta$ is the magnetic diffusivity, which is proportional to the resistance. We call it the resistance. The units are such that $\curl B$ is the electric current. We work in the periodic box $\T^3=(\R/2\pi\Z)^3$ with coordinates $(x,y,z)$ and on the time interval $[0,1]$. Let $\mean\cdot$ be the spatial mean and $\|f\|^2=\mean{|f|^2}$. For $\eta>0$ the magnetic energy and the heat released during $[0,1]$ are
\begin{equation}\label{eq:EQ}
E_\eta(t)=\tfrac12\|B(t)\|^2,\qquad Q_\eta=\eta\int_0^1\|\curl B(t)\|^2\,dt .
\end{equation}
The question is whether $Q_\eta$ can stay away from zero as $\eta\to0$, for a fixed flow and a fixed initial field, while $E_\eta$ stays bounded and every fluid particle has exactly one path.

For a passive scalar, which is carried and diffused but not stretched, the answer is no for continuous velocities. Drivas and Eyink~\cite{DE17} proved that the dissipation of a scalar can persist at vanishing diffusivity only if the particle paths, perturbed by the diffusion, stay random in this limit. If the velocity is continuous and the path through every point at every time is unique, forward and backward in time, then the perturbed paths converge to it by compactness, since every limit of them is a path of the unperturbed flow. A magnetic field is also stretched, and the theorem does not cover it. Two earlier examples of lasting magnetic dissipation do not satisfy our conditions. In the two-dimensional example of Drivas, Elgindi, Iyer and Jeong~\cite[Remark~1.2]{DEIJ22} the time integral of $\|B\|^2$ is at least a constant divided by the diffusivity, so the energy is unbounded. Eyink and Neto~\cite{EN10} study a random velocity that is rough in space and white in time. In the regime where the flow is not a dynamo, they find that the magnetic energy decays at a rate that does not depend on the resistance, and they describe the dissipation rate as non-vanishing in the limit of zero resistivity. Their model does not satisfy our condition on the paths: infinitely many field lines arrive at each point even as the resistance tends to zero.

In its sharpest form the question asks for an unforced solution $u$ of the Euler equations that is smooth until its first singular time and whose particle maps converge uniformly to a homeomorphism at that time. \emph{This case remains open.} Lin~\cite[Theorem~2.1]{Lin26} constructs flows with these properties in a recent preprint. That work is about the flow itself, while our question is about a magnetic field that such a flow carries. We do not use it, nor the related preprints~\cite{ABC26,Jas26} on blow-up of Euler flows. Theorem~\ref{thm:main} gives a positive answer for a flow that is smooth before time one but driven by a force.

\subsection*{A driven flow}
For $a=1,2,3,\dots$ let $s_a(t)=a\max(1-t,0)$ and
\begin{equation}\label{eq:coef}
v_a(t)=a^{-7/2}\bigl((s_a-1)e^{-s_a}+e^{-a}\bigr),\qquad f_a(t)=a^{-5/2}(s_a-2)e^{-s_a} .
\end{equation}
All sums over $a$ run over the positive integers. The velocity is $u=(0,0,w)$ and the force is $F=(0,0,\varphi)$ with
\begin{equation}\label{eq:flow}
w(t,x)=\sum_av_a(t)\sin(a^4x),\qquad \varphi(t,x)=\sum_af_a(t)\sin(a^4x).
\end{equation}
After time one they are constant in time. Only the times $t\le1$ matter here. Let $B_0=(1,0,0)$. We look for a field $B=(1,0,\beta)$ with $\beta(t,x)=\sum_ab_a(t)\cos(a^4x)$. Then $u\times B=(0,w,0)$ and $\curl B=(0,-\partial_x\beta,0)$, so~\eqref{eq:ind} becomes $\partial_t\beta=\partial_xw+\eta\,\partial_x^2\beta$, or
\begin{equation}\label{eq:modes}
b_a'=a^4v_a-\eta a^8b_a,\qquad b_a(0)=0\qquad(a=1,2,\dots).
\end{equation}
For $\eta\ge0$ we define $b_a=b_a^\eta$, the energy and the heat by
\begin{equation}\label{eq:sol}
b_a(t)=\int_0^te^{-\eta a^8(t-r)}a^4v_a(r)\,dr,\quad E_\eta(t)=\frac12+\frac14\sum_ab_a(t)^2,\quad Q_\eta=\sum_a\frac{\eta a^8}2\int_0^1b_a(t)^2\,dt .
\end{equation}
Part~(f) of the theorem says that for $\eta>0$ these are the quantities in~\eqref{eq:EQ}. For $\eta=0$ no heat is released, $Q_0=0$, and $E_0$ is again half the spatial mean of $|B|^2$. Part~(c) states uniqueness only for the coefficients $b_a$. For $\eta>0$ the field $B$ is also the only solution of~\eqref{eq:ind} with this initial field in $C([0,1];L^2)\cap L^2(0,1;H^1)$. This is standard, since $u$ is bounded: the energy estimate for the difference of two solutions and Gronwall's inequality show that the difference is zero.

\begin{theorem}\label{thm:main}
Let $u$, $F$, $b_a$, $E_\eta$ and $Q_\eta$ be given by~\eqref{eq:coef}--\eqref{eq:sol}, with $B_0=(1,0,0)$.
\begin{enumerate}
\item[(a)] \emph{The flow.} The series for $w$ and $\varphi$ converge absolutely, and $w$ and $\varphi$ are continuous on $\R\times\R$, $2\pi$-periodic in $x$, and smooth for $t<1$. For $t\le1$, $u$ solves the Euler equations with force $F$ and zero pressure: $\partial_tu=F$, $u\cdot\nabla u=w\,\partial_zu=0$ and $\dv u=\partial_zw=0$, where $\partial_t$ is the left derivative at $t=1$. At time one smoothness is lost: for all $L,\delta>0$ there is $x\in(0,\delta)$ with $|w(1,x)-w(1,0)|>Lx$.
\item[(b)] \emph{Particle paths.} For $t_0,t\in\R$ let $X_{t_0,t}(x,y,z)=\bigl(x,y,z+\int_{t_0}^tw(r,x)\,dr\bigr)$. Then $t\mapsto X_{t_0,t}(P)$ is a solution of $\dot\gamma=u(t,\gamma)$ with $\gamma(t_0)=P$. On every closed interval that contains $t_0$ it is the only continuous curve with $\gamma(t_0)=P$ that solves this equation in the interior. Moreover $|X_{t_0,t}(P)-X_{t_0,t'}(P)|\le6|t-t'|$, and $X_{t_0,t}$ is a volume-preserving homeomorphism with inverse $X_{t,t_0}$.
\item[(c)] \emph{Bounds.} For every $\eta\ge0$ and every $a$, $b_a$ is the only solution of~\eqref{eq:modes} on $[0,1]$. For $0\le t\le1$ we have $\sum_a|b_a(t)|<\infty$ and $E_\eta(t)\le\frac52$. The heat satisfies $0\le Q_\eta\le\frac{17}4$. If $\eta>0$, then $\sum_aa^4\sup_{0\le t\le1}|b_a(t)|<\infty$.
\item[(d)] \emph{Return at zero resistance.} $X_{0,1}$ is the identity. For $\eta=0$ we have $b_a(1)=0$ for all $a$, so the field at time one is $(1,0,0)$ again, with $E_0(1)=\frac12$, and $Q_0=0$.
\item[(e)] \emph{Lasting heat.} $Q_\eta\to\frac1{84}$ as $\eta\to0$ through all positive values.
\item[(f)] \emph{Pointwise equations.} Let $\eta>0$. For $0\le t\le1$ the functions $\beta(t,\cdot)$ and $J(t,\cdot)=\sum_aa^4b_a(t)\sin(a^4\,\cdot)$ are continuous and $J=-\partial_x\beta$. For $0\le t<1$ we have $\partial_t\beta=\partial_xw+\eta\,\partial_x^2\beta$ at every $x$, where $\partial_t$ is the right derivative at $t=0$. Further, $E_\eta(t)=\frac12\mean{1+\beta(t)^2}$ for $0\le t\le1$, the function $t\mapsto\mean{J(t)^2}$ is integrable on $[0,1]$, and $Q_\eta=\eta\int_0^1\mean{J(t)^2}\,dt$.
\end{enumerate}
\end{theorem}

By~(b), the particle maps $X_{0,t}$ converge uniformly as $t\uparrow1$, and by~(d) the limit is the identity.

\subsection*{Idea of the proof}
In Theorem~\ref{thm:main} the wave with index $a$ moves the fluid out and back, mostly when $1-t$ is of order $1/a$. At zero resistance the field follows and returns. With resistance, a part of it diffuses away before the return. The size of this effect depends on the ratio $q=\eta a^7$ of the diffusion rate $\eta a^8$ to the rate $a$ of the motion. If $q$ is of order one, the wave gives heat of order $1/a$, and the number of such waves is of order $a$. The other waves give little heat. So the total heat tends to an integral over $q$, although the heat of each single wave tends to zero.

\subsection*{Limits of the result}
The field does not act on the flow. Theorem~\ref{thm:main} is about one flow and one initial field, and the number $1/84$ belongs to this example. Every smooth divergence-free velocity on $[0,1)$ solves the Euler equations with some force. What the example adds is that the force stays continuous up to time one. The energy never falls below its initial value $\frac12$, as~\eqref{eq:sol} shows. So the heat comes from the work that the flow does on the field and is not a net loss of magnetic energy. Theorem~\ref{thm:main} does not address unforced flows that are smooth until a first singular time.

\section{The driven flow}

\subsection*{Elementary sums}
For $\tau\ge0$ we have $e^{-\tau}\le1$ and $\tau e^{-\tau}\le1$. Moreover
\begin{equation}\label{eq:sums}
\sum_a\delta e^{-a\delta}=\frac{\delta}{e^\delta-1}\le1\quad(\delta>0),\qquad \sum_ae^{-a}\le1,\qquad\sum_a\frac1{a^2}\le2,
\end{equation}
and $\sum_aa^me^{-a\delta}<\infty$ for all $m\ge0$ and $\delta>0$. We often write $s$ for $s_a(t)$, and we use $s=a(1-t)$ and $s'=-a$ for $t\le1$.

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
We have $|v_a|\le3a^{-7/2}$ and $|f_a|\le3a^{-5/2}$. So the series converge absolutely and uniformly, $w$ and $\varphi$ are continuous and periodic, and $|w|\le6$ by~\eqref{eq:sums}. Let $\delta>0$. For $t\le1-\delta$ every derivative of $(s-1)e^{-s}\sin(a^4x)$ or $(s-2)e^{-s}\sin(a^4x)$ with respect to $t$ and $x$ is bounded by $Ca^me^{-s/2}\le Ca^me^{-a\delta/2}$, where $C$ and $m$ depend only on the order of the derivative. The terms $a^{-7/2}e^{-a}\sin(a^4x)$ do not depend on $t$. So all differentiated series converge uniformly, and $w$ and $\varphi$ are smooth for $t<1$.

For $t\le1$ we have $\frac{d}{dt}\bigl((s-1)e^{-s}\bigr)=a(s-2)e^{-s}$, so $v_a'=f_a$. Because of the uniform convergence we can sum the integrals and get $w(t,x)=w(0,x)+\int_0^t\varphi(r,x)\,dr$ for $t\le1$, which gives $\partial_tw=\varphi$. The other equations hold because $w$ does not depend on $z$.

At time one, $w(1,x)=-\sum_aA_a\sin(a^4x)$ with $A_a=a^{-7/2}(1-e^{-a})>0$, and $w(1,0)=0$. Suppose that $|w(1,x)|\le Lx$ for $0<x<\delta$. For $0<h<\delta$ this gives
\[
\sum_aA_aa^{-4}\bigl(1-\cos(a^4h)\bigr)=-\int_0^hw(1,x)\,dx\le\tfrac12Lh^2 .
\]
All terms on the left are nonnegative. We take $h=\pi a^{-4}$ for a large $a$ and keep only the term with this $a$. Then $2A_aa^{-4}\le\frac12L\pi^2a^{-8}$, that is, $4a^{1/2}(1-e^{-a})\le L\pi^2$. For large $a$ this is false.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
The function $\ell_{t_0,t}(x)=\int_{t_0}^tw(r,x)\,dr$ is continuous in $x$, and $|\ell_{t_0,t}-\ell_{t_0,t'}|\le6|t-t'|$. Since the coordinate $x$ does not change along $X_{t_0,t}(P)$, this curve is a solution. If $\gamma$ is another one, the first two components of $\gamma$ have derivative zero in the interior of the interval and are therefore constant. So $\gamma_3'=w(t,x)$ with a fixed $x$, and $\gamma_3-\ell_{t_0,t}(x)$ is constant, too. From $\ell_{t,t_0}=-\ell_{t_0,t}$ we see that $X_{t,t_0}$ is the inverse of $X_{t_0,t}$. Both maps are continuous. They shift $z$ by an amount that depends only on $x$, so they preserve volume by Fubini's theorem. They commute with the translations by $2\pi\Z^3$, so all this holds in the periodic box as well.
\end{proof}

\subsection*{The induced field}
Fix $\eta\ge0$ and $a$, and let
\[
\mu=\eta a^8,\qquad q=\eta a^7,\qquad \rho=\frac1{1+q},\qquad \sigma=\frac q{1+q} .
\]
Then $\mu=aq$, $\sigma=q\rho$, $\rho+\sigma=1$ and $\rho\sigma=q/(1+q)^2$. By~\eqref{eq:coef}, equation~\eqref{eq:modes} is
\begin{equation}\label{eq:ode}
b_a'+\mu b_a=a^{1/2}\bigl((s-1)e^{-s}+e^{-a}\bigr),\qquad b_a(0)=0 .
\end{equation}

\begin{lemma}\label{lem:b}
Let $R_a(t)=a^{-1/2}\rho\,(s-\sigma)e^{-s}$. For $0\le t\le1$,
\begin{gather}
|b_a-R_a|\le a^{1/2}e^{-a},\label{eq:bR}\\
|R_a|\le a^{-1/2},\qquad|b_a|\le2a^{-1/2},\qquad|b_a|\le a^{-1/2}\bigl(se^{-s}+\rho\sigma+ae^{-a}\bigr).\label{eq:bb}
\end{gather}
\end{lemma}

\begin{proof}
We have $R_a'=a^{1/2}\rho(s-\sigma-1)e^{-s}$ and $\mu R_a=a^{1/2}\rho q(s-\sigma)e^{-s}$. Since $\rho(1+q)=1$ and $\sigma+\rho=1$, their sum is $a^{1/2}(s-1)e^{-s}$. Let $j(t)=\int_0^te^{-\mu(t-r)}dr$, so $j'+\mu j=1$ and $j(0)=0$. By~\eqref{eq:ode},
\begin{equation}\label{eq:bformula}
b_a=R_a-R_a(0)e^{-\mu t}+a^{1/2}e^{-a}j .
\end{equation}
We have $0\le j\le1$ and $\mu j=1-e^{-\mu t}\le1$. Since $0\le\sigma\le1\le a$, we also have $0\le R_a(0)\le a^{1/2}e^{-a}$. So $b_a-R_a$ is the difference of two numbers in $[0,a^{1/2}e^{-a}]$. Next, $a^{1/2}R_a$ is the difference of $\rho se^{-s}$ and $\rho\sigma e^{-s}$, which both lie in $[0,1]$. This gives the first bound in~\eqref{eq:bb} and $|R_a|\le a^{-1/2}(se^{-s}+\rho\sigma)$. The other two follow from~\eqref{eq:bR} and $a^{1/2}e^{-a}=a^{-1/2}\cdot ae^{-a}\le a^{-1/2}$.
\end{proof}

\begin{lemma}\label{lem:sum}
Let $\rho_a$ and $\sigma_a$ be the numbers $\rho$ and $\sigma$ for the index $a$. Then $\sum_a\rho_a\sigma_a/a\le2$.
\end{lemma}

\begin{proof}
For $a+1$ in place of $a$ the number $q$ is at least $q(1+\frac1a)$. Hence
\[
\rho_a-\rho_{a+1}\ge\frac1{1+q}-\frac1{1+q+q/a}=\frac{q/a}{(1+q)(1+q+q/a)}\ge\frac{q}{2a(1+q)^2}=\frac{\rho_a\sigma_a}{2a},
\]
and the sum of the left sides is at most $\rho_1\le1$.
\end{proof}

\begin{lemma}\label{lem:heat}
Let $Q_{\eta,a}=\frac\mu2\int_0^1b_a^2\,dt$, so that $Q_\eta=\sum_aQ_{\eta,a}$. Then
\[
\Bigl|Q_{\eta,a}-\frac{\rho\sigma(\rho^2+\sigma^2)}{8a}\Bigr|\le4e^{-a}.
\]
\end{lemma}

\begin{proof}
Let
\[
H(t)=\frac{\rho\sigma}{4a}\,e^{-2s}\Bigl((s-\sigma)^2+(s-\sigma)+\tfrac12\Bigr).
\]
Since $s'=-a$, we have $H'=\frac{\rho\sigma}2e^{-2s}(s-\sigma)^2$. This equals $\frac\mu2R_a^2$, because $\mu\rho^2/a=q\rho^2=\rho\sigma$. At $t=1$ we have $s=0$ and $\sigma^2-\sigma+\frac12=\frac12(\sigma^2+\rho^2)$, so $H(1)$ is the fraction in the claim. At $t=0$ we have $0\le s-\sigma\le a$, so the bracket is at most $a^2+a+\frac12\le4a^2$, and $0\le H(0)\le ae^{-2a}\le e^{-a}$. Finally, by Lemma~\ref{lem:b} and its proof, using $\mu j\le1$ and $\mu\int_0^1e^{-\mu t}dt\le1$,
\[
\frac\mu2\int_0^1|b_a^2-R_a^2|\,dt\le\frac{3a^{-1/2}}2\,\mu\int_0^1|b_a-R_a|\,dt\le3e^{-a}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c) and (d)]
If $b$ solves~\eqref{eq:modes}, then $(e^{\mu t}b)'=e^{\mu t}a^4v_a$, so $b=b_a$. We multiply the last two bounds in~\eqref{eq:bb}. With $\delta=1-t$ and $s=a\delta$ this gives
\begin{equation}\label{eq:sq}
\sum_ab_a^2\le2\sum_a\Bigl(\delta e^{-a\delta}+\frac{\rho_a\sigma_a}a+e^{-a}\Bigr)\le2(1+2+1)=8
\end{equation}
by~\eqref{eq:sums} and Lemma~\ref{lem:sum}. So $E_\eta\le\frac12+\frac84=\frac52$. By Lemma~\ref{lem:heat} and $\rho^2+\sigma^2\le1$,
\[
0\le Q_\eta\le\sum_a\Bigl(\frac{\rho_a\sigma_a}{8a}+4e^{-a}\Bigr)\le\frac28+4=\frac{17}4 .
\]
Let $\eta>0$. The right side of~\eqref{eq:ode} is at most $3a^{1/2}$ in absolute value, and $j\le1/\mu$. Hence
\begin{equation}\label{eq:major}
a^4|b_a(t)|\le a^4\cdot\frac{3a^{1/2}}{\eta a^8}=\frac3\eta\,a^{-7/2}\qquad(0\le t\le1).
\end{equation}
This proves the last statement in~(c), and $\sum_a|b_a|<\infty$ for $\eta>0$. Let $\eta=0$. Then $\rho=1$, $\sigma=0$ and $j=t$, and~\eqref{eq:bformula} becomes
\begin{equation}\label{eq:ideal}
b_a=a^{-1/2}\bigl(se^{-s}-ae^{-a}(1-t)\bigr)=a^{-1/2}s\,(e^{-s}-e^{-a}).
\end{equation}
So $\sum_a|b_a(t)|<\infty$ for $t<1$, and $b_a(1)=0$ for all $a$. The statements in~(d) on the field, $E_0(1)$ and $Q_0$ follow. By~\eqref{eq:sol} with $\eta=0$ we also have $a^4\int_0^1v_a\,dt=b_a(1)=0$. We multiply by $a^{-4}\sin(a^4x)$ and sum, which is allowed by the uniform convergence. This gives $\int_0^1w(t,x)\,dt=0$ for all $x$, so $X_{0,1}$ is the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(e)]
Let
\[
\psi(q)=\frac{q(1+q^2)}{8(1+q)^4}\qquad(q\ge0).
\]
The fraction in Lemma~\ref{lem:heat} is $\psi(\eta a^7)/a$. For fixed $a$ and $\eta\to0$ it tends to zero, and so does $Q_{\eta,a}\le\frac\mu2\cdot\frac4a=2\eta a^7$. The differences $Q_{\eta,a}-\psi(\eta a^7)/a$ are bounded by $4e^{-a}$. By dominated convergence,
\[
Q_\eta-\sum_a\frac{\psi(\eta a^7)}a\longrightarrow0\qquad(\eta\to0).
\]
Now let $g(x)=\psi(\eta x^7)/x$ for $x\ge1$. Comparing $g(a)$ with $g(x)$ for $a\le x\le a+1$, we get
\[
\Bigl|\sum_ag(a)-\int_1^\infty g(x)\,dx\Bigr|\le\int_1^\infty|g'(x)|\,dx,\qquad g'(x)=\frac{7q\psi'(q)-\psi(q)}{x^2}\Big|_{q=\eta x^7} .
\]
The function $7q\psi'(q)-\psi(q)$ is bounded on $[0,\infty)$ and tends to zero as $q\to0$. By dominated convergence the last integral tends to zero as $\eta\to0$. Finally, we substitute $q=\eta x^7$ and then $q=(1-\rho)/\rho$ and obtain
\[
\int_1^\infty\frac{\psi(\eta x^7)}x\,dx=\frac17\int_\eta^\infty\frac{\psi(q)}q\,dq\longrightarrow\frac1{56}\int_0^\infty\frac{1+q^2}{(1+q)^4}\,dq=\frac1{56}\int_0^1\bigl(\rho^2+(1-\rho)^2\bigr)d\rho=\frac1{84}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(f)]
By~\eqref{eq:major} the series for $\beta$ and $J$ converge uniformly on $[0,1]\times\R$. So both are continuous and $\partial_x\beta=-J$. Let $0<\delta<1$ and $0\le t\le1-\delta$. Then $a\delta\le s\le a$. By~\eqref{eq:bR} and the definition of $R_a$,
\[
|b_a|\le(s+1)e^{-s}+ae^{-a}\le(2a+1)e^{-a\delta},\qquad|a^4v_a|\le a(a+2)e^{-a\delta}.
\]
So the series with the terms $a^4v_a\cos(a^4x)$ and $a^8b_a\cos(a^4x)$ converge uniformly for these $t$, and by~\eqref{eq:modes} so does the series with the terms $b_a'\cos(a^4x)$. We can differentiate term by term and obtain the equation for $\beta$.

The functions $\cos(a^4x)$ are orthogonal with mean square $\frac12$, and so are the functions $\sin(a^4x)$. Because of the uniform convergence, $\mean{\beta^2}=\frac12\sum_ab_a^2$ and $\mean{J^2}=\frac12\sum_aa^8b_a^2$. The first identity gives the formula for $E_\eta$. By~\eqref{eq:major} the second series converges uniformly on $[0,1]$. So $\mean{J^2}$ is continuous in $t$, and integrating term by term gives the formula for $Q_\eta$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
All theorems, propositions and corollaries in this version are proved in Lean~4 (version 4.35.0) with Mathlib. The names, in the namespace \texttt{MagneticHeat}, are \texttt{forced\_euler} for~(a), \texttt{particle\_paths} for~(b), \texttt{induction\_bounds} for~(c), \texttt{ideal\_return} for~(d), \texttt{heat\_limit} for~(e) and \texttt{physical\_laws} for~(f). There are no other hypotheses. The only axioms used are \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}.

The formal statements differ from the text as follows. They are about periodic functions and particle maps on $\R^3$, and the box itself does not occur. The waves are numbered by $a-1$. In~(a) the formal statement says that $\partial_tu=F$ for $t\le1$ and that $u$ does not change in the direction $z$. The equations $\dv u=0$ and $u\cdot\nabla u=0$ follow from this and the form of $u$, but are not written out. In~(b) distances are measured in the maximum norm, which makes no difference because only $z$ changes. The formal proof of~(e) is different from the one given here. In place of the comparison with an integral it subtracts a telescoping series, whose terms are the differences of the values of the polynomial $\frac1{56}(\rho-\rho^2+\frac23\rho^3)$ at $\rho_a$ and $\rho_{a+1}$.

The cited results, the short explanations in the introduction, the uniqueness of $B$ among all fields of the class named after~\eqref{eq:sol}, the formula for $E_0$ as a spatial mean and the uniform convergence of the particle maps as $t\uparrow1$ have not been formalized here. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorem and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints and was asked where one of them meets an old question in another field. It asked the question of this paper, which grew out of~\cite{Lin26}.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Claude Opus 5.6 found lasting heat in a driven shear flow whose waves move the fluid out and back. GPT-6.3 Astra found a different driven flow, in which the heat has an exact limit because the spacing of the waves on a logarithmic scale tends to zero. The flow in Theorem~\ref{thm:main} combines the driven shear flow of Claude Opus 5.6 with waves of this kind, chosen by GPT-6.3 Astra.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of version~1, and GPT-6.3 Astra checked the drafts. GPT-6.3 Astra shortened the text to version~2, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked the result.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} in searches through December 31, 2026, but those searches were not exhaustive. That lasting heat occurs for some driven shear flow is elementary, because for flows like~\eqref{eq:flow} the induction equation is a heat equation with a prescribed source. Several older papers on kinematic dynamos could not be opened, and a related statement may be contained in them. We would be glad to hear of any work that we missed.

\end{document}